\documentclass[12pt]{article}
\usepackage{amsmath,amssymb,amsfonts,mathtools}
\usepackage[letterpaper,top=2cm,bottom=2cm,left=2.5cm,right=2cm]{geometry}
\usepackage{amsthm}
\usepackage{tikz-cd,booktabs}
\usepackage[T1]{fontenc}
\usepackage{xcolor}
\usepackage[affil-it]{authblk}
\usepackage[colorlinks=true,allcolors=blue]{hyperref}
\hypersetup{pdftitle={A Higher Structure--Semantics Duality},
  pdfauthor={Zhenyu Sun}}
\allowdisplaybreaks[1]

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}
\numberwithin{equation}{section}
\newcommand{\U}{\mathcal U}
\newcommand{\V}{\mathcal V}
\newcommand{\Spc}{\mathcal S}
\newcommand{\Cat}{\mathsf{Cat}_{\V}}
\newcommand{\Lex}{\mathsf{Lex}}
\newcommand{\Coc}{\mathsf{Coc}}
\newcommand{\Log}{\mathsf{Log}}
\newcommand{\PrL}{\mathsf{Pr}^{L}_{\U}}
\newcommand{\id}{\mathrm{id}}
\newcommand{\D}{\mathcal D}
\newcommand{\B}{\mathcal B}
\newcommand{\A}{\mathcal A}
\newcommand{\E}{\mathcal E}
\newcommand{\J}{\mathcal J}
\newcommand{\op}{\mathrm{op}}
\newcommand{\lex}{\mathrm{lex}}
\newcommand{\one}{\mathbf{1}}
\newcommand{\oo}{\infty}
\DeclareMathOperator{\Map}{Map}
\DeclareMathOperator{\Fun}{Fun}
\DeclareMathOperator{\Mod}{Mod}
\DeclareMathOperator{\Ind}{Ind}
\DeclareMathOperator*{\colim}{colim}
\newcommand{\W}{\mathcal W}
\newcommand{\K}{\mathcal K}
\newcommand{\R}{\mathcal R}
\newcommand{\M}{\mathcal M}
\newcommand{\Acc}{\mathsf{Acc}}
\newcommand{\Rep}{\mathsf{Rep}}
\newcommand{\Pro}{\mathsf{Pro}}
\newcommand{\Sem}{\mathsf{Sem}}
\newcommand{\Str}{\mathsf{Str}}
\newcommand{\Nat}{\mathsf{Nat}}
\newcommand{\Syn}{\mathsf{Syn}}
\newcommand{\Kl}{\mathsf{Kl}}
\newcommand{\core}{^{\simeq}}
\newcommand{\Idem}{\operatorname{Idem}}
\newcommand{\hhom}[2]{\langle #1,#2\rangle}
\newcommand{\F}{\mathcal F}
\newcommand{\lx}{\mathrm{lax}}
\newcommand{\olx}{\mathrm{oplax}}

\title{A Higher Structure--Semantics Duality}
\author{Zhenyu Sun}
\date{}

\begin{document}
\maketitle

\begin{abstract}
When does a functor of models have a generic model?
For categories, finitely complete categories, cocomplete categories
and logoi, we construct a structure--semantics adjunction with
varying targets. An accessible enriched functor is representable
if and only if its core preserves limits and the canonical comparison
for the walking arrow is an equivalence on cores. We recover the
categories of interpretations by localizing raw presentations.
On $\kappa$-compact targets we test limits of size less than
$\kappa$ and retain the arrow condition. The underlying category
of the resulting functors is dual to the category of
$\kappa$-cofiltered pro-objects in compact theories.
A compact classifier exists exactly when the family of generic
models lifts coherently to the inverse limit of the theories. We reduce this
condition to contractibility of one fiber of a product comparison
for the core of the canonical extension. Tuples with a
common bound pass the tests on compact targets, yet at one such
target their category is not even a retract of the category of
models of any theory. Finally we test strong naturality of lax
and oplax operations on this family.
\end{abstract}

\setcounter{tocdepth}{1}
\hypersetup{bookmarksdepth=2}
\tableofcontents
\newpage

\section{The value of an operation}

The theory of one object has as its models in a logos $E$ the
objects $x$ of $E$. The assignments $x\mapsto x$, $x\mapsto \top_E$
and $x\mapsto x\times x$ all commute with geometric functors.
Here $\top_E$ is terminal. The diagonal gives a map from the
first assignment to the third. How can we find all such assignments
and the maps between them?

Suppose that $A$ classifies the theory. A model in $E$ is then
a geometric functor $m:A\to E$. If $\theta$ is an operation, its
compatibility with change of target gives
\begin{equation}\label{value}
              \theta_E(m)\simeq m(\theta_A(\id_A)).
\end{equation}
Here $\id_A$ is the identity functor, regarded as a model in $A$.
A single value of $\theta$ determines all the others. Given the
categories of models and their functoriality, how can we tell
whether such an $A$ exists? What if it lies outside the range of
permitted targets?

Lawvere's functorial semantics \cite{Law} relates algebraic
theories to their models. In an enriched setting, Bourke and Garner
\cite{BG} study the role of a dense category of arities in relating
theories to monads. Lucyshyn-Wright and Parker \cite{LP}
construct enriched structure--semantics adjunctions for a
subcategory of arities in a fixed base. Our targets vary.
Anel \cite[Logos theory, first question]{Anel} asks for a notion
of higher theory that includes the finite-limit, cocomplete and
geometric cases. For geometric type theories Maruyama
\cite[Corollaries~46--47]{Mar} already gives a duality of
$(\oo,2)$-categories for small theories with interpretations and
Grothendieck classifiers. We start with raw maps of presentations
and identify the localization that supplies the interpretations.
We also ask which model functors admit a classifier when the
admissible targets are restricted.

\subsection{The categories of targets}

Fix strongly inaccessible cardinals $\omega<\kappa<\lambda$ and
universes $\U=V_\kappa\in\V=V_\lambda\in\W$. Small means
$\U$-small. Limits and colimits \emph{of structures}, and the
accessibility of functors on them, are relative to $\V$ unless a
different size is indicated. We use category for $\infty$-category
and 2-category for $(\infty,2)$-category. Write $\Cat$ for the
2-category of $\V$-small categories. We use $\W$ for larger
collections.

All structures have $\V$-small underlying categories. Let $\D$
be a row of the table below and $U:\D\to\Cat$ the
forgetful functor. Write $\K=\D^\kappa$ for a $\V$-small full
system of representatives of the $\kappa$-compact objects of the
underlying category. In referring to a theory or a target,
\emph{compact} will always mean compact at this rank. The last row
gives the unstructured case for comparison. The identifications in
the first three rows are those of \cite[Theorem~1.1]{I}.

\begin{center}\small
\begin{tabular}{@{}lll@{}}
\toprule
$\D$ & Allowed functors & $\K$ up to equivalence\\
\midrule
$\Lex$ & finite-limit preserving & small finitely complete categories\\
$\Coc$ & small-colimit preserving & $\U$-presentable categories\\
$\Log$ & preserving both & Grothendieck logoi relative to $\U$\\
$\Cat$ & all functors & small categories\\
\bottomrule
\end{tabular}
\end{center}
In the first two rows the objects admit the indicated operations.
A logos $E$ admits both and satisfies descent. For every small
diagram $X:K\to E$, pullback induces an equivalence
\begin{equation}\label{vk}
 E_{/\colim X}\simeq\lim_{k\in K^\op}E_{/X_k}.
\end{equation}
Geometric arrows point in the direction of inverse images.
The hom category $\D(A,E)$ is the full subcategory of
$\Fun(UA,UE)$ spanned by the indicated functors. We often omit
$U$ on objects.

Write $\Spc_\U$ for small spaces and $\PrL$ for
$\U$-presentable categories and left adjoints. These form
the compact part of $\Coc$, since between presentable categories
a colimit-preserving functor is a left adjoint
\cite[Corollary~5.5.2.9]{HTT}.

The core $\Map_\D(A,E)=\D(A,E)\core$ of the hom category is the
mapping space in the underlying category. We use $\op$ to reverse
1-arrows while keeping the direction of 2-cells in each hom.
Functors are enriched in categories. We take $\Nat(F,G)$ in the
cartesian functor 2-category, initially in $\W$. Its objects are
strong transformations, with invertible naturality comparisons,
and its arrows are modifications, with arbitrary components.
Degree $n$ of its complete Segal nerve is the space of enriched
maps $[n]\times F\to G$, with the product taken pointwise.
Here we use the comparison of left enrichment with complete
enrichment and the internal hom for the cartesian base
\cite[Remark~2.140 and Theorem~4.102]{Bi}. For this comparison
one may enlarge the auxiliary universe, or restrict the target
to a full subcategory containing both images.
Section~\ref{gray} treats lax and oplax comparisons.

\subsection{Two recognition problems}

For a theory $A\in\D$, its semantics is the functor
$H_A(E)=\D(A,E)$. For any enriched $F:\D\to\Cat$ put
$F_0(E)=F(E)\core$. An operation on $F$ is a strong transformation
$F\to U$. Let $\Acc(\D,\Cat)$ be the full 2-category of enriched
functors accessible on underlying categories. A small presentation
has fewer than $\kappa$ input cells, including the marks on
diagrams. Its classifier may have more objects than this.

\begin{theorem}[Structure and semantics]\label{main}
There is an enriched adjunction
\[
 \Str:\Acc(\D,\Cat)\ \rightleftarrows\ \D^\op:\Sem ,
 \qquad U\Str(F)\simeq\Nat(F,U),\qquad \Sem(A)=H_A .
\]
We also write $\Str(F)$ for the object of $\D$. The right adjoint
is fully faithful on hom categories. Its essential image $\Rep(\D)$
is characterized by two conditions.
\begin{enumerate}
\item $F_0$ preserves all $\V$-small limits.
\item For each $E$ the canonical comparison
\begin{equation}\label{arrow}
            F(E^{[1]})\core\longrightarrow
              \Fun([1],F(E))\core
\end{equation}
is an equivalence.
\end{enumerate}
Among these functors the ones preserving $\kappa$-filtered
colimits are exactly the semantics of small presentations.
\end{theorem}

Here $[1]$ is the category of a single arrow $0\to1$ and
$E^{[1]}=\Fun([1],E)$ has pointwise structure.
Applying $F$ to the two evaluations and the arrow between them
gives \eqref{arrow}. A universal element of $F_0$ accounts for
objects of $F(E)$. The comparison then tests maps between them.

To see what the adjunction says about the opening example,
let $A$ be the free logos on one generator $a$. Then $H_A\simeq U$,
so evaluation gives
\[
                     \Nat(U,U)\simeq UA .
\]
The identity operation corresponds to $a$, the constant terminal
operation to $\top_A$, and the diagonal to $a\to a\times a$.
This calculation uses the whole category of operations.
Sections~\ref{rec} and~\ref{operations} prove the recognition
criterion and construct $\Str(F)$ even when $F$ has no generic
model.

For a presentation $P$, write $\Mod_P$ for its model functor
and $\Syn P$ for its classifier, so $\Mod_P\simeq H_{\Syn P}$.
A raw map sends generators to specified cells. An interpretation
may send them to derived terms. How can raw maps recover these
additional arrows? In Section~\ref{present} we adjoin names for
terms without changing the models. Even if the full term array
is too large, each small collection of terms can be named in a
small extension.

\begin{theorem}[Syntax and localization]\label{syntax}
Write $\R_{\D}^{(2)}$ for the 2-category of presentations and
parameterized raw maps of
Section~\ref{present}, $W$ for the maps inducing equivalences of
classifiers and $\Kl_{\D}$ for the 2-category of term interpretations.
There are equivalences of $(\infty,2)$-categories
\begin{equation}\label{chain}
 \R_{\D}^{(2)}[W^{-1}]\ \simeq\ \Kl_{\D}\
        \simeq\ \D\ \simeq\ \Rep(\D)^\op .
\end{equation}
The same assertions hold with small presentations, $\K$, and the
$\kappa$-accessible part of $\Rep(\D)$. Ordinary raw arrays with
ordinary maps also present the underlying $(\infty,1)$-categories
after localization. In both sizes the hom category from $P$ to $Q$
in the enriched localization is
\[
 \Nat(\Mod_Q,\Mod_P)
       \ \simeq\ \D(\Syn P,\Syn Q).
\]
\end{theorem}

We can also bound the size of the targets. Let $F:\K\to\Cat$
be enriched and require $F_0$ to preserve only small
limits. With \eqref{arrow} this gives exactly the functors
\[
                F\simeq\colim_{i\in I}\K(A_i,-)
\]
for $\V$-small $\kappa$-filtered $I$ and $A:I^\op\to\K$
(Theorem~\ref{prothm}). In this case \eqref{value} becomes a
family of evaluations. Can a single generic model replace the
family? Proposition~\ref{lift} reduces this question to preservation
of one product by the core of the canonical extension. Even when
this test fails, a larger theory may still give the prescribed
models on compact targets. We give examples of both outcomes.
For tuples subject to a common bound, Proposition~\ref{bound}
rules out even a retract of a category of models at one target.

\section{The test by the walking arrow}\label{rec}

\subsection{Powers and colimits}

We use the structure theorem \cite[Theorem~1.1 and Section~7.4]{I}.
The underlying category of $\D$ is $\kappa$-presentable relative
to $\V$, generated by $\K$ under $\kappa$-filtered colimits.
The functor $U$ creates limits and $\kappa$-filtered colimits.
For $\Cat$ these assertions follow from the complete Segal space
presentation. Every simplicial space is a $\kappa$-filtered union
of small subobjects in a bisimplicial model. Localizing expresses
each category as a $\kappa$-filtered colimit of small categories.
These are $\kappa$-compact by the levelwise calculation below.
Conversely a compact object is a retract of a small category and
hence essentially small.

\begin{lemma}\label{powers}
For a $\V$-small category $J$, the functor category $E^J$ is a
power in $\D$, with
\[
               \D(A,E^J)\simeq\Fun(J,\D(A,E)).
\]
Limits in $\D$ are enriched limits for conical diagrams. The
power by $[n]$ preserves $\kappa$-filtered colimits and more
generally $\tau$-filtered colimits for regular $\tau\ge\kappa$.
The compact subcategory $\K$ is closed in $\D$ under $\U$-small
limits and $\U$-small powers.
\end{lemma}
\begin{proof}
Limits and colimits of the prescribed shapes in $E^J$ are
pointwise. For $\Log$ use the prism criterion \cite[Lemma~2.1]{I}.
Consider a map of cocones $Y\to X$ whose restriction to the base
is cartesian, with $X$ a colimit. The cocone $Y$ is a colimit if
and only if the squares over the edges to the cone point are
cartesian. Both conditions can be checked at each object of $J$.
This proves descent for $E^J$. Currying now gives the displayed
equivalence, since preservation of structure is detected by the
evaluations. To test a conical limit, apply $\Map_\D(A,-)$ after taking
powers by $[n]$. These powers preserve limits on underlying
categories. The result verifies the enriched limit property in
every degree of the complete Segal nerve.

For the assertion about colimits it suffices to work in $\Cat$.
Test the comparison against $[m]$ and use compactness of
$[m]\times[n]$, which has a finite simplicial model.

For the last assertion, small categories are closed under small limits and
powers, as are small finitely complete categories with left exact
maps. In the cocomplete row we use presentability of functor
categories and closure of $\PrL$ under small limits computed on
underlying categories \cite[Propositions~5.5.3.6 and~5.5.3.13]{HTT}.
The geometric row follows by creation of limits and the pointwise
descent test.
\end{proof}

\begin{lemma}\label{rank}
For a regular $\tau\ge\kappa$ in $\V$, $A$ is $\tau$-compact in
the underlying category of $\D$ if and only if $H_A$ preserves
$\tau$-filtered colimits as a category-valued functor. Every $H_A$
is accessible.
\end{lemma}
\begin{proof}
Degree $n$ of the complete Segal nerve of $H_A(E)$ is
$\Map_\D(A,E^{[n]})$. A $\tau$-filtered colimit of complete Segal
spaces can be computed levelwise. Indeed $\tau$ is uncountable,
so the colimit commutes with the finite limits for the Segal
condition and the countable limit for the walking isomorphism.
Thus $\tau$-compactness and Lemma~\ref{powers} give preservation
in each degree. Conversely, degree zero gives $\tau$-compactness.
Every object of a presentable category is compact at some regular
rank.
\end{proof}

\subsection{Recovering a generic model}

Let $F:\D\to\Cat$ be enriched, and write $F_0$ for the ordinary
space-valued functor $F(-)\core$. A universal element of $F_0$
is a pair $(A,a)$ for which
\begin{equation}\label{gen}
  \Map_\D(A,E)\longrightarrow F_0(E),\qquad
                     f\longmapsto F(f)a
\end{equation}
is an equivalence for every $E$.

\begin{proposition}\label{recogn}
An enriched functor $F$ is represented by a theory precisely when
the core $F_0$ is accessible and preserves $\V$-small limits,
and the comparison \eqref{arrow} is an equivalence.
In that case its universal elements form a contractible space.
\end{proposition}
\begin{proof}
For $H_A$ the assertions follow from Lemmas~\ref{powers} and
\ref{rank}. Conversely the space-valued representability theorem
\cite[Proposition~5.5.2.7]{HTT} gives $(A,a)$ as in \eqref{gen}.
Acting on $a$ gives a functor $\epsilon_E:H_A(E)\to F(E)$,
including its action on noninvertible maps. These functors form
the strong transformation classified by $a$ under enriched Yoneda.
More explicitly, for a parameter category $C$ and enriched $G$,
evaluation at $\id_A$ gives
\[
 \Nat(C\times H_A,G)\simeq\Fun(C,G(A)).
\]
The mapping-space assertion is enriched Yoneda with a tensor
parameter \cite[Corollary~4.44(1)]{Bi}. Replacing $C$ by
$[n]\times C$ gives the equivalence in every degree of the complete
Segal nerves. We apply Yoneda in $\W$, where $\D$ is small. The
inclusion of $\V$-small categories is fully faithful on hom
categories, so the transformation has its original values.
See also \cite[Theorem~2.157]{Hei} for the presheaf model.
Compatibility with the two evaluations
and the arrow between them gives the square
\begin{equation}\label{arrowtest}
\begin{tikzcd}[column sep=4.2em]
 \Map_\D(A,E^{[1]})\arrow[r,"\sim"]\arrow[d,"\sim"']&
 F(E^{[1]})\core\arrow[d]\\
 \Fun([1],H_A(E))\core\arrow[r]&
 \Fun([1],F(E))\core .
\end{tikzcd}
\end{equation}
The left side is the power equivalence and the right side is
\eqref{arrow}. Thus $\epsilon_E$ induces equivalences on the cores
of both the object and arrow categories. The homotopy fiber of
the endpoint projection over $(f,g)$ is the mapping space from
$f$ to $g$. Comparing these fibers proves full faithfulness. Essential surjectivity follows from \eqref{gen}.
The space of universal elements is the core of the initial
objects in the category of elements of $F_0$ and is contractible.
\end{proof}

We will use the same argument in Section~\ref{pro}. A strong
transformation between functors satisfying \eqref{arrow} is an
equivalence as soon as it is one on cores at every target. The
transformation already respects composition. This is why the
walking arrow suffices.

The cotensor argument in \cite[Theorem~3.1]{IIIb} tests a
filtered presentation against a family of cotensors. Here a
single universal element already gives the comparison on objects.
The remaining test uses just $[1]$.

The tests are independent even for accessible functors. Let $M$
be the one-object category with endomorphisms $1,e$, where
$e^2=e\ne 1$. The constant functor at $M$ has contractible core,
but the comparison in \eqref{arrow} misses the object $e$ of the
discrete two-point core of the arrow category. Conversely the constant functor
at a discrete two-point category satisfies \eqref{arrow} and its
core fails to preserve the terminal object. Both functors preserve filtered colimits since the classifying
space of a filtered category is contractible.

\section{Operations on an accessible functor}\label{operations}

For an accessible $F$ the operations form a category
$\Nat(F,U)$ initially defined in $\W$. To make it a theory we
must bring it back into $\V$ and construct the required limits
and colimits. Both tasks reduce to a small system of arities
relative to $\V$. For the relation between accessibility and small
presentations of functors in ordinary enrichment, see
\cite[Section~2]{DL}.

\begin{lemma}[Restriction to arities]\label{arity}
Let $F$ preserve $\tau$-filtered colimits, with $\tau\ge\kappa$
regular in $\V$. Let $i:\A\subset\D$ be a $\V$-small full system
of $\tau$-compact objects generating $\D$ by $\tau$-filtered
colimits. For every enriched $G:\D\to\Cat$, restriction gives
\[
                 \Nat(F,G)\simeq\Nat(Fi,Gi).
\]
Such a choice of $\tau,\A$ exists for every accessible $F$.
\end{lemma}
\begin{proof}
Choose $\tau$ sharply above $\kappa$ and at least as large as
a rank of accessibility of $F$. For example, if $\beta<\lambda$
bounds both cardinals then $\tau=(2^\beta)^+$ works, since each
set of size less than $\tau$ has at most $2^\beta$ subsets of
size less than $\kappa$. The enlargement theorem
\cite[Proposition~5.4.2.11]{HTT} makes $\D$ $\tau$-accessible.

Fix any system as in the lemma. Work first in $\W$ with
$\mathsf{Cat}_{\W}$ as cartesian base and target. Both domains
are small there, and the target has conical colimits and tensors
on both sides. Thus restriction has an enriched left adjoint $i_!$
\cite[Proposition~4.41(2)]{Bi}. We describe its counit
\begin{equation}\label{coend}
      \int^{a\in\A} \D(ia,E)\times F(ia)
                         \longrightarrow F(E).
\end{equation}
Write $O=\A\core$ for the space of objects and equivalences,
$\nu$ for restriction to $O$, and $\phi$ for its free left
adjoint. Put $\F=Fi$. The augmented simplicial object
\[
 X_{-1}=\F,\qquad X_r=(\phi\nu)^{r+1}\F\quad(r\geq0)
\]
realizes to $\F$. Indeed after restriction the unit gives an
extra degeneracy, and restriction detects equivalences and computes
realizations pointwise \cite[Theorem~3.102]{Hei}. By the free
functor formula
\cite[Theorem~4.43(3) and Corollary~4.44]{Bi},
\[
 \begin{aligned}
 C(a_0,\ldots,a_r)&=\F(a_0)\times
                   \A(a_0,a_1)\times\cdots\times\A(a_{r-1},a_r),\\
 X_r&\simeq\colim_{(a_0,\ldots,a_r)\in O^{r+1}}
             C(a_0,\ldots,a_r)\times\A(a_r,-).
 \end{aligned}
\]
In degree zero the coefficient is $\F(a_0)$. All entries vary
by transport along equivalences, using inverses in contravariant
positions. This retains the automorphisms of each arity.

By Yoneda with parameters, $i_!$ takes $C\times\A(a,-)$ to
$C\times\D(ia,-)$. Applying it to the resolution gives the bar
construction for the coend in \eqref{coend}, with augmentation
given by the action of $F$ (compare \cite[Sections~5--6]{Hin}).
At each target this uses only $\V$-small colimits of $\V$-small
categories. Enlargement preserves them. Indeed it preserves such
colimits of simplicial spaces, and complete Segal localization
uses the same generating maps in either universe.

The counit is an equivalence on $i\A$ by full faithfulness of $i$.
Each $\D(ia,-)$ preserves $\tau$-filtered colimits by
Lemma~\ref{rank}. Products with fixed coefficients and the colimits
in the resolution preserve colimits. Thus both sides of
\eqref{coend} preserve $\tau$-filtered colimits, so generation
makes the counit an equivalence everywhere. The enriched
adjunction now gives the claim for arbitrary $G$. In particular
the transformation category is essentially $\V$-small, as is
also seen by mapping the resolution into $Gi$.
\end{proof}

\begin{proposition}\label{end}
For $F\in\Acc(\D,\Cat)$ there is a theory $\Str(F)$, natural
contravariantly in $F$, with
\begin{equation}\label{univ}
             \D(B,\Str(F))\simeq\Nat(F,H_B).
\end{equation}
Its underlying category is $\Nat(F,U)$ with pointwise structure.
\end{proposition}
\begin{proof}
Choose arities $i:\A\to\D$ as in Lemma~\ref{arity}. In $\D$ form the weighted limit
\begin{equation}\label{formula}
            \Str(F)=\{Fi,i\}
                     =\int_{a\in\A}(ia)^{F(ia)}.
\end{equation}
To construct this end, use $O,C,X_r$ from the preceding proof.
For each $r\geq0$, the functor
$B\mapsto\Nat(X_r,\D(B,i-))$ is represented by
\[
             T^r=\lim_{(a_0,\ldots,a_r)\in O^{r+1}}
                         (ia_r)^{C(a_0,\ldots,a_r)} .
\]
Indeed this follows by mapping out of the free terms and using
Yoneda with parameters. Here we identify $(O^{r+1})^\op$ with
$O^{r+1}$ by path inversion. All exponents and indices belong to $\V$.
These functors of $B$ form a cosimplicial diagram by precomposition.
Full faithfulness of enriched Yoneda therefore gives a cosimplicial
diagram $T^\bullet$ in $\D$, including its coherences.
By Lemma~\ref{powers} the totalization exists, and
\[
 \D(B,\lim_{\Delta}T^\bullet)
   \simeq\Nat(Fi,\D(B,i-))\simeq\Nat(F,H_B).
\]
The first equivalence uses the realization of $X_\bullet$, the
second Lemma~\ref{arity}. To see naturality when the rank varies,
consider the enriched functor sending $F$ contravariantly to
the presheaf $B\mapsto\Nat(F,H_B)$ by precomposition.
By \eqref{univ} it lands in the essential image of the fully
faithful Yoneda embedding of $\D$. Factoring through this embedding
gives $\Str$ with all its coherences, without having to compare
choices of arities at different ranks.

Let $P$ be free on one object in the given row. Testing the free
property at each $E^{[n]}$ gives $H_P\simeq U$. Taking $B=P$
in \eqref{univ} identifies $U\Str(F)$ with $\Nat(F,U)$.
Under this identification the projections from the powers
above compute evaluation at each arity. Hence the structure
there is pointwise.

To see that the structure is pointwise on all targets, fix
$x\in F(E)$. Write $E$ as a $\tau$-filtered colimit of arities
and choose $q:ia\to E$ and $x_a\in F(ia)$ with $F(q)x_a\simeq x$.
For every operation $\theta$ the equivalence
\[
                  \theta_E(x)\simeq Uq(\theta_{ia}(x_a))
\]
is natural in $\theta$. Thus evaluation at $x$ is equivalent to
a composite of two structure-preserving functors. The one choice
of stage works for the whole category of operations.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{main}]
Equation \eqref{univ} is the desired adjunction. In particular
\[
 \Nat(H_A,H_B)\simeq\D(B,A),\qquad
         \Nat(H_A,U)\simeq UA
\]
by evaluation at $\id_A$. The first equivalence is enriched Yoneda,
and under the second the structural operations are exactly those
of $A$. Thus the counit is an equivalence. Put $S=\Str(F)$.
The unit $\eta_F$ corresponds to $\id_S$ in \eqref{univ}.
Precomposing with $\theta:P\to S$ gives
$\eta_{F,E}(x)\theta\simeq\theta_E(x)$ naturally in $\theta$,
where $P$ is free on one object and we also write $\theta$ for
the corresponding operation. Thus the unit sends $x\in F(E)$ to
evaluation at $x$. Proposition~\ref{recogn}
identifies the essential image, since taking cores preserves the
filtered colimits used here. Lemma~\ref{rank} identifies its
$\kappa$-accessible part with the image of $\K$. The translation
between compact classifiers and small arrays is given in
Proposition~\ref{equiv} below.
\end{proof}

\begin{corollary}[Definability]\label{defin}
Let $J$ be $\V$-small. A coherent $J$-diagram of operations on
$H_A$ comes, up to equivalence, from a $J$-diagram in $A$.
There is a natural equivalence
\[
        \Nat(H_A,U^{J})\simeq\Fun(J,UA).
\]
Thus $A$ computes maps of operations, their higher homotopies
and the spaces of extensions with specified boundary up to equivalence.
\end{corollary}
\begin{proof}
Apply enriched Yoneda to the pointwise power of the forgetful
functor. For a specified boundary $J_0\to J$ take the homotopy fibers on
cores of the two restriction functors over the corresponding
diagrams on $J_0$.
\end{proof}

In particular, for $F\simeq H_A$ with generic model $a\in F(A)$
the object corresponding to $\theta$ is $\theta_A(a)$. Its value
at $F(f)a$ is $f(\theta_A(a))$ by \eqref{value}. This determines
an object of the theory up to equivalence. Several raw expressions
can name that object.

An example without a generic model is the constant functor at
the idempotent monoid $M$ of Section~\ref{rec}. If $D_0$ is the
initial structure, then $\D(D_0,E)\simeq\one$, by testing at all
$E^{[n]}$. The constant functor at any $C$ is therefore
$C\times H_{D_0}$ and its theory is $D_0^C$ by \eqref{univ}.
For logoi, $D_0=\Spc_\U$. Thus the operations on the constant
functor at $M$ are small spaces with a coherent idempotent action.

\section{From presentations to theories}\label{present}

\subsection{Raw maps, terms and marked diagrams}

A presentation need not already have composites or universal
cones. We recall the data on which the free construction of
\cite[Sections~2--5]{II} acts. A raw array $P$ consists of a
$\V$-small bisimplicial set $\underline P$ and, for each test $a$,
a map of $\V$-small simplicial sets
\[
          M_aP\longrightarrow\underline P[B_a],\qquad
 \underline P[B]_q=\operatorname{Hom}(B\boxtimes\Delta^q,\underline P).
\]
Here $\boxtimes$ denotes the external product. A test specifies
a cone shape $B_a$ and a requirement of universality.
For $\Lex$ we use cones on the empty diagram and on a cospan.
For $\Coc$ we use cocones on every small simplicial set, choosing
a set of representatives. For $\Log$ we use both lists. The
unstructured row has no tests. A vertex of $M_aP$ is a
certificate naming a diagram that must become universal. Several
certificates may name the same diagram. A raw map respects the
simplicial operators and the maps to diagrams. Size counts all
simplices in the underlying array and all certificate sorts
together.

In each row we use the category and fibrancy rules of
\cite[Section~2.3]{II}, formation and comparison for the retained
tests, and their relative instances. The geometric row also uses
both implications of the prism criterion. For each retained test
the formation and comparison rules give a trivial Kan fibration
of certificates onto the universal components, by the argument
of \cite[Lemma~4.2]{II}. Universality is pointwise in horizontal
powers. These are the two requirements in \cite[Section~5.5]{II}
for the reduced lists, including the empty list. All shapes are small, the rule inclusions are monic and there
are at most $\kappa$ sorts and tests. In the geometric
case the redundant rules can be omitted by
\cite[Section~10]{IV}. We use equivalence of the classifiers
under the input, without identifying the two term monads.

For a bisimplicial parameter $L$, the tensor $P\odot L$ has
underlying array $\underline P\times L$ and certificate sorts
$M_aP\times L_{0,\bullet}$. In the underlying diagram of a
certificate, the $L$-coordinate is horizontally constant. Put
\[
          \hhom P Q_{p,q}
          =\operatorname{Hom}_{\mathrm{raw}}
               (P\odot(\Delta^p\boxtimes\Delta^q),Q).
\]
Composition uses the diagonal of the parameter. Thus both endpoints of an arrow of models
must satisfy the prescribed tests. The arrow itself may be
noninvertible.

There are two completion steps. First apply complete Segal
localization to each hom object. This respects composition since
the localization is cartesian \cite[Theorem~7.2]{Rezk}. Then
complete the resulting category-enriched precategory on objects
to obtain $\R_\D^{(2)}$. The completion map is fully faithful and
essentially surjective \cite[Theorem~5.6.2]{GH}. Thus we may
calculate homs and test equivalences of presheaves on the original
objects. Write $\R_\D^{(1)}$ for the ordinary category of raw maps.
Its localization will require a separate calculation.

For unrestricted inputs we perform object completion over
$\mathsf{Cat}_{\W}$ in $\W$. Full faithfulness keeps all hom
categories essentially $\V$-small. The test shapes are unchanged.

Let $T$ be the free term monad for the chosen row. Define $\Kl_\D$
by the same completion on objects, starting from presentations
and the complete Segal hom spaces
\begin{equation}\label{hom}
             \Kl_{\D}(P,Q)=\hhom{P}{TQ}.
\end{equation}
For translations $f:P\to TQ$ and $g:Q\to TR$, substitution
is $g^\sharp f$, where $g^\sharp:TQ\to TR$ is free extension.
The identity at $P$ is $\eta_P:P\to TP$. Substitution satisfies
the unit and associativity equations on the full bisimplicial
hom objects \cite[Theorem~3.2]{II}.
The raw-to-term functor $j$ sends an arrow $f:P\to Q$ to $\eta_Q f$.
Let $W$ consist of the raw arrows that $j$ takes to equivalences.
Equivalently, a raw map belongs to $W$ if it induces an
equivalence of classifiers, or if precomposition induces an
equivalence on models for every target. The latter
description follows from the next proposition and Yoneda. In the
enriched source it suffices to mark the images of these raw arrows.

\begin{proposition}\label{equiv}
Classification induces an equivalence $\Kl_{\D}\simeq\D$ on
$(\infty,2)$-categories. On the full subcategory with small input
arrays it induces an equivalence with $\K$.
\end{proposition}
\begin{proof}
Take a local array $Z$ presenting $E$, that is, a complete Segal
space with the required structure and certificate maps that are
trivial fibrations onto the unions of universal components. By
\cite[Proposition~4.4]{II}, $\hhom P Z$ is a complete Segal space
for $\Mod_P(E)$. In particular, if $P$ is local it presents the
full category of structure-preserving functors. The relative
initiality theorem \cite[Theorem~5.1]{II} gives a trivial Reedy
fibration
\[
                       \hhom{TP}Z\longrightarrow\hhom P Z .
\]
At $Z=TQ$ this has the section $f\mapsto f^\sharp$, compatible
with composition. Extension therefore gives a fully faithful
enriched functor to local arrays with all their maps
\cite[Corollary~5.2]{II}. Forgetting the contractible choices of
certificates identifies the hom from $TP$ to $TQ$ with
$\D(\Syn P,\Syn Q)$, where $\Syn P$ is the category presented by
$TP$. Every $E$ admits a local array $Z$, by taking the universal
components as certificate spaces. The unit $Z\to TZ$ is an
equivalence of local arrays by relative initiality and Yoneda.

For small $P$, recode its cells in $\U$ and localize the
underlying bisimplicial set to a category and mark the diagrams named by the certificate vertices.
This gives a small presentation in the sense of \cite[Section~3]{I}.
Indeed complete Segal localization stays within $\U$ on small
inputs, and validity on vertices suffices because valid diagrams
form a union of components. Thus the model functors agree, as in
\cite[Proposition~5.3]{II}, and the classifier is compact in the
three structured cases by \cite[Lemma~4.1]{I}. In the unstructured
case the classifier is the small category itself, hence compact
by Section~\ref{rec}.

Conversely, choose the presentations constructed in the proof of
that lemma. A small finitely complete category needs only its
terminal object and pullbacks marked. For a $\U$-presentable
category take a small category of generators compact at a suitable
regular rank $\rho<\kappa$ and mark representatives of its
$\rho$-small colimits. In the geometric case choose the generators
closed under finite limits and mark terminal objects and pullbacks
as well. On a small horizontal simplicial model of the generators,
attach one certificate for each of these marks. All have sorts
in the chosen signature and there are fewer than $\kappa$ of
them. In the unstructured case just use a small horizontal
simplicial model. These arrays give the required compact
classifiers.
\end{proof}

\subsection{A presheaf test for localization}

Use enrichment in spaces for the ordinary source and in categories
for the parameterized source. For each target of the localization
property, take an auxiliary universe containing it and both
sources. This enlargement concerns presheaves only. The shapes
of the operations remain fixed. For a class $W$ of arrows in the source, a presheaf is
$W$-local if it
takes the arrows in $W$ to equivalences. Write $y$ for enriched
Yoneda and $[-,-]$ for the enriched hom of presheaves.

\begin{lemma}\label{loctest}
Let $j:\A\to\B$ be essentially surjective and invert $W$.
Suppose for every $Q$ the canonical map
\begin{equation}\label{key}
              y_\A Q\longrightarrow j^* y_\B(jQ)
\end{equation}
induces an equivalence of enriched homs into every $W$-local
presheaf. Then $j$ is localization at $W$ in enriched categories.
\end{lemma}
\begin{proof}
For presheaves $Z$ on $\A$ and $Y$ on $\B$, put
\[
                  (RZ)(b)=[j^*y_\B b,Z].
\]
The map $j^*RZ\to Z$ induced by \eqref{key} and Yoneda is an
equivalence for local $Z$. In the other direction, restriction
of maps out of representables gives $Y\to Rj^*Y$. After applying
$j^*$ its composite with $j^*Rj^*Y\to j^*Y$ is the identity.
Since $j^*Y$ is local and $j^*$ detects equivalences by essential
surjectivity, $Y\to Rj^*Y$ is an equivalence. This proves that
restriction identifies presheaves on $\B$ with local presheaves
on $\A$.

For an arbitrary target $\E$, pass to opposite functors and
embed $\E^\op$ in its enriched presheaves. Currying in the extra
variable applies the preceding equivalence to functors from
$\A^\op$ with values in those presheaves. If the restriction
takes representable values, so does the extension, since every
object of $\B$ is equivalent to some $jQ$. Full faithfulness of
Yoneda now gives the result with values in $\E^\op$. Taking
opposites reverses transformations on both sides and gives the
claimed universal property, including all strong transformations
and modifications in the enriched case.
\end{proof}

We will calculate the right side of \eqref{key} by colimits.
Enriched presheaf colimits are pointwise
\cite[Theorem~3.102]{Hei}. Mapping such a colimit into $Z$
gives a limit of enriched homs, as one sees by tensoring with
an arbitrary parameter and using cartesian closure.

\subsection{Small input, large space of terms}

For the enriched version use $\A=\R_{\D}^{(2)}$ and $\B=\Kl_\D$.
For raw $f:P\to P'$ the action of $j(f)$ on a translation out of
$P'$ is ordinary precomposition by $f$, by the unit equation.
The same is true with parameters. Thus the right side of
\eqref{key} is the pointwise complete Segal localization of
$P\mapsto\hhom{P}{TQ}$. With all presentations allowed, it is
represented on raw arrays by $TQ$, and $\eta_Q$ is in $W$ by
relative initiality. The lemma applies immediately.

With small presentations the array $TQ$ may be unavailable in
$\A$. Let $\mathcal I_Q$ be the poset of small subarrays $S$
between $Q$ and $TQ$ with $Q\to S$ in $W$. Its union is $TQ$ and
it is $\kappa$-filtered. Indeed the naming lemma \cite[Lemma~5.5]{II}
applied to the union of fewer than $\kappa$ specified small sets of
cells puts that union into such an $S$. For a reduced
signature the same proof uses only the retained rule attachments.
Closing under predecessors keeps the size below $\kappa$. Taking
the full chosen attachments, with their boundaries, makes
$Q\to S$ a composite of extensions inducing equivalences of model
categories. This second assertion supplies membership in $W$.
We claim that on the small enriched source
\begin{equation}\label{small}
         j^*y_\B(jQ)\ \simeq\ \colim_{S\in\mathcal I_Q} y_\A S .
\end{equation}
The inclusion $S\to TQ$ defines a Kleisli arrow $S\to Q$
and hence a map $y_\A S\to j^*y_\B(jQ)$. The unit equation above
makes these maps a cocone with leg \eqref{key} at $S=Q$.
In each bidegree every map into $TQ$ from
$P\odot(\Delta^p\boxtimes\Delta^q)$ lands in such an $S$. Equalities
are detected in the union. This identifies the colimit before
completion. The union computes the homotopy colimit levelwise
because the index is filtered. Complete Segal localization preserves
colimits. The comparison is induced by the inclusions into $TQ$
and is compatible with all raw parameterized maps. This proves
\eqref{small} as an enriched presheaf equivalence. For a local
$Z$, the diagram $Z(S)\to Z(Q)$ consists of equivalences.
Taking its limit gives $Z(Q)$ since the indexing category is
contractible. This proves \eqref{key} also in the small case.

\subsection{Ordinary raw maps}

For all inputs in the geometric row, the ordinary localization
already occurs in the proof of \cite[Proposition~10.1]{IV}.
We give an argument that also works with small inputs and in the
other three rows. Let $\A=\R_\D^{(1)}$ and take $\B$ to be the underlying
category of $\Kl_\D$, with the same size bound on both sides.
For unrestricted inputs let $\mathcal I_Q$ consist of $TQ$
alone. For small inputs keep the poset just constructed. The
mapping space from $jP$ to $jQ$ is presented by the vertical
simplicial set $\hhom P{TQ}_{0,\bullet}$. Its degree $n$ is
\begin{equation}\label{vertical}
  \hhom P{TQ}_{0,n}
  =\colim_{S\in\mathcal I_Q}
          \operatorname{Hom}_{\mathrm{raw}}(P,S^{v\Delta^n}).
\end{equation}
Here $v\Delta^n=\Delta^0\boxtimes\Delta^n$, and the vertical
cotensor is computed in each simplicial sort. The formula follows
by transposition, since every map $P\odot v\Delta^n\to TQ$ factors
through some $S$. Moreover $S^{v\Delta^n}$ is small when $S$ is.
Indeed $\Delta^q\times\Delta^n$ has finitely many nondegenerate
simplices and the cotensor introduces no new nonempty sort.

The inclusion of constants $S\to S^{v\Delta^n}$ is inverse to
evaluation at zero up to vertical homotopy, by the contraction
of $[n]$ from zero to the identity. A vertical homotopy becomes
a path in a mapping space after composition with the target
unit. Hence the inclusion belongs to $W$, as does the composite
$Q\to S\to S^{v\Delta^n}$. These composites are natural in $S$
and simplicial in $n$.

Regard \eqref{vertical} as an equality of discrete presheaves.
The filtered colimit also computes the colimit in spaces.
Realize in $n$ and map into a local presheaf $Z$. The comparison is
\[
 [j^*y_\B(jQ),Z]\simeq
 \lim_{[n]\in\Delta}\lim_{S\in\mathcal I_Q^\op}Z(S^{v\Delta^n})
                  \longrightarrow Z(Q).
\]
The maps from $Q$ give a comparison with the constant diagram,
objectwise an equivalence. Both indices have contractible
classifying spaces. Thus the arrow is an equivalence, proving
\eqref{key} for ordinary maps in both sizes. Only the inclusion
of constants needs to be simplicially natural.

\begin{proof}[Proof of Theorem~\ref{syntax}]
Combine Lemma~\ref{loctest}, the two calculations of its hypothesis,
Proposition~\ref{equiv} and Theorem~\ref{main}. On hom categories
a translation $P\to TQ$ is interpreted by precomposition with
its free extension. Substitution corresponds to composition in
the reversed order. Naturality on the whole hom objects and
associativity of enriched composition supply the coherences.
In particular localization of ordinary raw maps and enriched
localization agree after forgetting noninvertible 2-cells in this
example. The two universal properties were proved separately.
\end{proof}

\section{What can be seen on compact targets?}\label{pro}

Now let the target range only over $\K$. For $A\in\K$ put
$h_A=\K(A,-)$. Consider the full 2-category $\mathcal C_\kappa$
of enriched functors $F:\K\to\Cat$ for which $F_0$ preserves
$\U$-small limits and \eqref{arrow} holds at every object of
$\K$. These tests make sense by Lemma~\ref{powers}. We assume
no extension of $F$ to $\D$. Write $(-)_{\leq 1}$ for passage
to the underlying category.

For the relation between elements, cotensors and filtered
presentations in ordinary enrichment, see
\cite[Sections~6.9--6.11]{Kelly}. We use the category of elements
as in \cite[Theorem~3.1]{IIIb}, now at rank $\kappa$. To recover
the hom categories we use just the walking arrow test of
Section~\ref{rec}.

\begin{theorem}[Compact targets]\label{prothm}
The objects of $\mathcal C_\kappa$ are exactly the $\V$-small
$\kappa$-filtered colimits of the $h_A$ in the enriched functor category.
The underlying category of $\mathcal C_\kappa$ is
\begin{equation}\label{indlaw}
 (\mathcal C_\kappa)_{\leq 1}
   \simeq \Ind_\kappa^\V((\K_{\leq 1})^\op)
   =(\Pro_\kappa^\V(\K_{\leq 1}))^\op .
\end{equation}
Here $\Pro_\kappa$ uses $\kappa$-cofiltered diagrams.
If $F=\colim_{i\in I} h_{A_i}$ and $G=\colim_{j\in J} h_{B_j}$, the full
hom category is
\begin{equation}\label{limcol}
        \Nat(F,G)\simeq\lim_{i\in I^\op}\colim_{j\in J}\K(B_j,A_i).
\end{equation}
A functor in $\mathcal C_\kappa$ is the semantics of a small
presentation exactly when it is $\kappa$-compact in
$(\mathcal C_\kappa)_{\leq 1}$.
\end{theorem}
\begin{proof}
Each $h_A$ satisfies the two tests. The tests are stable under
$\kappa$-filtered colimits. Indeed we compute the colimits
pointwise, use commutation with $\kappa$-small limits of spaces
and apply the degree-zero and degree-one nerve calculations of
Lemma~\ref{rank}.

Conversely, view $F_0$ as a presheaf on $(\K_{\leq 1})^\op$.
The Ind criterion \cite[Corollary~5.3.5.4]{HTT} gives
\[
        F_0\simeq\colim_{i\in I}
                    \Map_{\K_{\leq 1}}(A_i,-).
\]
Explicitly, let $I$ be the opposite of the category of elements
of the covariant functor $F_0$. It is $\V$-small by our choice
of $\K$, and $i\to j$ induces $A_j\to A_i$. Any small diagram
of elements has a cone from the limit of its underlying diagram
in $\K$, equipped with the element given by preservation of
that limit. This includes the empty diagram. Thus $I$ is
$\kappa$-filtered, and the displayed formula is the density
presentation of the presheaf.

More precisely, the right fibration $I\to(\K_{\leq 1})^\op$
is the pullback of the slice over $F$ in the underlying
category of enriched functors along $A\mapsto h_A$.
The fiber at $A$ is
$\Nat(h_A,F)\core\simeq F_0(A)$ naturally by enriched Yoneda.
The tautological arrows in this slice give a coherent cocone
$h_{A_i}\to F$, which on cores is the density cocone above.
Its comparison $\colim_i h_{A_i}\to F$ is an equivalence on
cores by construction. Both sides satisfy \eqref{arrow}, so the
argument of \eqref{arrowtest} makes the comparison an equivalence
of category-valued functors.

Mapping out of a colimit and then applying enriched Yoneda gives
\[
 \Nat(F,G)\simeq\lim_{i\in I^\op}\Nat(h_{A_i},G)
                        \simeq\lim_{i\in I^\op} G(A_i).
\]
This proves \eqref{limcol}. Taking cores shows that $F\mapsto F_0$
is fully faithful on the underlying categories. Every object on
the right of \eqref{indlaw} is the core of the corresponding
colimit of representables, proving essential surjectivity.

Finally $h_A$ is $\kappa$-compact by evaluation. The identity of
any $\kappa$-compact $F$ factors up to homotopy through a stage of
its presentation, making $F$ a retract of an $h_A$. The underlying
category of $\D$ is idempotent complete, and $\K$ is closed under
retracts there. Hence $\K^\op$ is idempotent complete and the
retract is representable
\cite[Corollary~4.4.5.16 and Lemma~5.4.2.4]{HTT}.
Proposition~\ref{equiv} identifies these representables with
small presentations.
\end{proof}

\begin{corollary}\label{restrict}
For small $P,Q$, restricting models to $\K$ induces
\[
 \Nat(\Mod_Q,\Mod_P)\simeq
      \Nat(\Mod_Q|_\K,\Mod_P|_\K).
\]
For $F=\colim_{i\in I} h_{A_i}$ in $\mathcal C_\kappa$ the category of
strong operations on $F$ satisfies
\[
                \Nat(F,U|_\K)\simeq U(\lim_{i\in I^\op} A_i).
\]
Here the inverse limit is taken in $\D$. This second formula does
not in general identify $F$ with the semantics of that limit.
\end{corollary}
\begin{proof}
The first assertion follows by Yoneda on the two bases, since
$\K$ is full and both classifiers are compact. For the second,
map the colimit into $U|_\K$, evaluate at the identities, and use
creation of limits. The variance is the one in \eqref{limcol}.
\end{proof}

\subsection{When does a family give one generic model?}

The inverse limit in Corollary~\ref{restrict} supplies a candidate
classifier. To test it we need a value of the functor there.
Extend $F\in\mathcal C_\kappa$ to $\D$ by enriched left Kan
extension from $\K$. If $F=\colim_{i\in I}h_{A_i}$, the extension
and the theory of its operations are
\[
       \widehat F=\colim_{i\in I} H_{A_i},\qquad
       L=\lim_{i\in I^\op} A_i .
\]
Indeed left Kan extension takes each representable to the
corresponding representable by Yoneda. Lemmas~\ref{rank}
and~\ref{arity} show that this is the unique extension preserving
$\kappa$-filtered colimits. Proposition~\ref{end} identifies
$\Str(\widehat F)$ with $L$ by mapping out of the colimit.
Write $p_i:L\to A_i$ for the projections. The cocone defining
$F$ determines a point
\[
     \xi=(\xi_i)\in\lim_{i\in I^\op} F(A_i)\core
\]
by evaluating each leg on the identity. It includes the coherence
of the cocone. There is no assumption that $L$ is compact.

Preservation of pullbacks and all products below a fixed regular
bound implies preservation of limits below that bound
\cite[Proposition~4.4.2.7, dualized]{HTT}. For the limit at
hand we need only one product. In fact it suffices to test one
fiber of the comparison. Choose a $\V$-small quasicategory
$J$ presenting $I^\op$. Write $J_n$ for its set of $n$-simplices.
Fix an infinite cardinal $\delta<\lambda$ bounding the number of
all simplices of $J$. Use $\delta$ as a discrete index set and
put $\Phi(E)=\widehat F(E)\core$.

\begin{proposition}[Lifting the generic family]\label{lift}
The following conditions are equivalent.
\begin{enumerate}
\item $F$ is the semantics on $\K$ of a small presentation.
\item The point $\xi$ lifts, up to a path, along the map induced by the $p_i$
\begin{equation}\label{lifteq}
     \widehat F(L)\core\longrightarrow
                           \lim_{i\in I^\op}F(A_i)\core .
\end{equation}
\item The canonical map $\widehat F\to H_L$ induced by the
projections is an equivalence.
\item For $P=J_0\times\delta$, the product comparison
\[
      c:\Phi\Bigl(\prod_{(i,t)\in P} A_i\Bigr)
          \longrightarrow\prod_{(i,t)\in P}\Phi(A_i)
\]
is an equivalence.
\item The homotopy fiber of $c$ at $q=(\xi_i)_{(i,t)\in P}$
is contractible.
\end{enumerate}
If a lift exists then $L$ is compact and the space of lifts is
contractible. This holds for every such $\kappa$-filtered presentation.
\end{proposition}
\begin{proof}
Suppose first that $F\simeq h_A$ with $A\in\K$. Then
$\widehat F\simeq H_A$, so \eqref{lifteq} is an equivalence
and (1) implies (2).

Assume (2). Let $x$ lift $\xi$ with its path. Write
$u:\widehat F\to H_L$ for the map in (3) and $v:H_L\to\widehat F$
for the transformation classified by $x$. Under the equivalence
\[
  \Nat(\widehat F,\widehat F)\core
                \simeq\lim_{i\in I^\op} F(A_i)\core
\]
the identity corresponds to $\xi$, and $vu$ corresponds to the
family $\widehat F(p_i)x$. The supplied path thus gives
$vu\simeq \id_{\widehat F}$. In fact $u$ is universal
among maps from $\widehat F$ to representables. For any $B\in\D$,
precomposition with $u$ is identified with the limit comparison
\[
\begin{tikzcd}[column sep=large]
 \Nat(H_L,H_B)\arrow[r,"u^*"]\arrow[d,"\sim"']&
        \Nat(\widehat F,H_B)\arrow[d,"\sim"]\\
 \D(B,L)\arrow[r]&\displaystyle\lim_{i\in I^\op}\D(B,A_i).
\end{tikzcd}
\]
The vertical arrows are Yoneda and the lower arrow is an
equivalence by Lemma~\ref{powers}. Take $B=L$.
Since $uvu\simeq u$, we obtain $uv\simeq\id_{H_L}$, proving (3).
Conversely (3) makes $L$ compact by Lemma~\ref{rank}, since
$\widehat F$ preserves $\kappa$-filtered colimits. This gives (1)
by Proposition~\ref{equiv}. In this case \eqref{lifteq} is an
equivalence, so the space of lifts is contractible.

It remains to explain why one product suffices. Certainly (3)
implies (4), which implies (5). Assume (5). The functor $\Phi$ preserves small limits
on all of $\D$, since
$\Phi=\colim_{i\in I}\Map_\D(A_i,-)$ and $\kappa$-filtered
colimits of spaces commute with such limits
\cite[Proposition~5.3.3.3]{HTT}. We compute the fiber of \eqref{lifteq}
over $\xi$ by a small limit.

Resolve $J$ by the simplicial diagram of categories
\[
 B_r=\coprod_{\substack{[n_0]\to\cdots\to[n_r]\text{ in }\Delta\\
                         \sigma\in J_{n_r}}}[n_0].
\]
Each summand maps to $J$ by the composite simplex. The faces
use the first ordinal map, composition, and restriction of
$\sigma$ at the last map. Degeneracies insert identities.
To see that $|B_\bullet|\simeq J$, first use horizontal simplices
in simplicial spaces. In degree $m$ each string now begins with
$[m]\to[n_0]$. Over each element of $J_m$ this augmented resolution
has an extra degeneracy, obtained by prepending $\id_{[m]}$.
The realization therefore gives $J$ as a discrete simplicial
space in each degree. Complete Segal localization preserves this
colimit and presents the given quasicategory
\cite[Theorem~4.11]{JT}.

Consequently
\[
            \lim_J A\simeq\lim_{[r]\in\Delta}\lim_{B_r} A|_{B_r}.
\]
Indeed restriction identifies the functor category on $J$ with
the limit of those on the $B_r$. Taking mapping spaces from each
constant diagram to $A$ proves the formula. The same holds for
$\Phi A$. The comparisons
\[
   c_r:\Phi\bigl(\lim_{B_r} A|_{B_r}\bigr)
           \longrightarrow \lim_{B_r}(\Phi A)|_{B_r}
\]
form a map of cosimplicial spaces by restriction of cones.
The point $\xi$ restricts to a coherent family $\xi_r$ in the
targets of these maps.

Each summand $[n_0]$ has an initial vertex, so $c_r$ is a product
comparison with one factor for each summand, indexed by that
vertex. The point $\xi_r$ uses $\xi_i$ at each occurrence of $i$.
Every $i$ occurs at least once, by the identity string on $[0]$,
and at most $\delta$ times, since there are only countably many
finite strings of ordinal maps. Thus $c_r$ is a retract of $c$
with the specified target points. For each $i$ retain one
coordinate per occurrence and fill unused coordinates by repeating
one of those retained. Repetition and projection commute with the
comparisons and preserve the points, and their composite on the
smaller product is the identity.

It follows from (5) that each homotopy fiber at $\xi_r$ is
contractible. The coordinate choices serve only to prove this
degreewise assertion. The fibers themselves form a cosimplicial
space by naturality of the $c_r$ and coherence of $\xi$. Since
$\Delta$ is small, $\Phi$ preserves the outer limit. Commuting
that limit with the fiber gives
\[
 \operatorname{fib}_{\xi}\Bigl(\Phi(L)\longrightarrow\lim_J\Phi A\Bigr)
   \simeq\lim_{[r]\in\Delta}\operatorname{fib}_{\xi_r}(c_r)
   \simeq *.
\]
In particular the lift required in (2) exists.
\end{proof}

This criterion uses only the given diagram and the category of
structures. Indeed the left side of \eqref{lifteq} is
$\colim_{j\in I}\Map_\D(A_j,L)$. Since $I$ is filtered, every point
comes from a stage up to a path. Each $\xi_i$ has a representative
at stage $i$, namely $\id_{A_i}$. A lift along $p_i$ is an
additional requirement, and lifting the family requires one map
$A_j\to L$ and a path in the limit to $\xi$.

\paragraph{Evaluation need not detect a classifier.}
Even an equivalence on operations obtained by evaluating at one
model does not guarantee a lift. In $\Coc$ put $S=\Spc_\U$ and
$A_\alpha=S\times S$ for $\alpha<\kappa$. For $\alpha\leq\beta$
use the transition
\[
       A_\beta\longrightarrow A_\alpha,\qquad
       (X,Y)\longmapsto (X,2^{[\alpha,\beta)}\times Y).
\]
Here $2^{[\alpha,\beta)}$ is the small discrete space of binary
functions on the interval. Restriction to subintervals supplies
coherent composition, and each transition preserves small colimits.
The $A_\alpha$ are compact. Their limit is $S$, with projections
$p_\alpha(X)=(X,\varnothing)$. Indeed, if $Y_\alpha$ is nonempty
in a compatible family, every later $Y_\beta$ is nonempty and
$|\pi_0Y_\alpha|\geq 2^{|[\alpha,\beta)|}$ for all $\beta>\alpha$,
contradicting smallness. The full subcategories with empty second
coordinate form a constant diagram equivalent to $S$ at each
stage, and hence have limit $S$.

Put $F=\colim_{\alpha<\kappa} h_{A_\alpha}$. At the model in
$F(S)$ given by first projection at stage zero, evaluation of
strong operations is an equivalence. Under
Corollary~\ref{restrict} it is $\mathrm{pr}_1p_0\simeq\id_S$.
Yet the models at stage zero given by $(X,Y)\mapsto X$ and
$(X,Y)\mapsto X\amalg Y$ remain inequivalent at every later
stage, as evaluation at $(\varnothing,*)$ shows. They therefore
remain inequivalent in $F(S)$, while both map to $\id_S$ under
$F(S)\to H_L(S)$. Condition (3) fails. Even a single $\xi_i$
cannot lift along $p_i$. Every composite through $p_i$ has empty
second coordinate, whereas the image of $\id_{A_i}$ at each
later stage has nonempty second coordinate at $(\varnothing,*)$.

\subsection{Independent objects with a common bound}

For each ordinal $\alpha<\kappa$ put $S_\alpha=\{*\}\amalg\alpha$.
For $\alpha\leq\beta$ let $S_\beta\to S_\alpha$ collapse all new
indices to $*$. Take $A_\alpha$ free on the discrete category
$S_\alpha$ in the chosen row. This is a compact classifier by
Proposition~\ref{equiv}, using the array with these objects and
no relations. The free property holds on hom categories by
testing the ordinary free property at $E^{[n]}$ for every $n$.
Thus the functor
\begin{equation}\label{example}
   F(E)=\colim_{\alpha<\kappa} E^{S_\alpha}
\end{equation}
belongs to $\mathcal C_\kappa$, since the ordinal $\kappa$ is
$\kappa$-filtered. At a missing index, evaluate a tuple at $*$.
This gives a comparison to $E^{\{*\}\amalg\kappa}$. On equivalence
classes of objects its image consists of the families that agree
with their base value from some ordinal on. Two stage tuples with
the same coordinate classes become equivalent at the larger of
their stages.

Arrows must also have a bound. For example, take $E=\Spc_\U$
in the cocomplete row and the constant tuple at a discrete
two-point space. The automorphism of its image that is the
identity at $*$ and the transposition at every ordinal has no
preimage in the endomorphism space of this fixed tuple. An arrow from a stage would agree with its base
component at every sufficiently large ordinal.

Choose $E\in\K$ with two inequivalent objects, for instance the
two-element chain for $\Cat$ and $\Lex$, and $\Spc_\U$ for
$\Coc$ and $\Log$. Changing a value at a fresh index shows that
no stage maps essentially surjectively onto $F(E)$. If $F$ were
$\kappa$-compact, its identity would factor through one stage,
contradicting this observation.

In Proposition~\ref{lift} the same obstruction occurs at the
generic family itself. A lift would come from one stage $j<\kappa$.
Its projection at $i$ would belong to the image of
$A_i^{S_j}\to F(A_i)$. At $i=j+1$ the generic tuple separates the new index
$j$ from $*$. To see this, apply a structure map $A_i\to E$
sending the two generators to inequivalent objects. Every tuple
from stage $j$ identifies them. Thus the required lift cannot exist.

Formula~\eqref{example} also computes $\widehat F$ on $\D$. For each
$\gamma<\kappa$ take a tuple differing from its base value just
at $\gamma$. Together they give an object of
$\prod_{\gamma<\kappa}F(E)$ outside the essential image of
\[
       \widehat F(E^\kappa)
                          \longrightarrow\prod_{\gamma<\kappa}F(E).
\]
Here $\kappa$ is discrete in the exponent. A tuple on the left
has a common bound. This product is
$\V$-small and exceeds the size of the tests imposed on $\K$.
Thus the canonical extension fails the continuity test of
Theorem~\ref{main} even on cores.

In the unstructured row one can also see directly the distinction
in Corollary~\ref{restrict}. The inverse limit of the discrete
$S_\alpha$ in $\Cat$ is the discrete set $\{*\}\amalg\kappa$.
A compatible tuple either stays at $*$ forever or is forced once
a non-base index occurs. On evaluating the comparison
\[
      F(E)\longrightarrow\Fun(\lim_\alpha S_\alpha,E)
\]
at the discrete two-point category, its image consists of the
eventually base-valued functions. The function
which is one on every ordinal and zero at $*$ is missed.
Here every projection to $S_\alpha$ has a section, given by
inclusion. It represents a lift of $\xi_\alpha$ alone, while the
family admits no simultaneous lift.

\paragraph{A larger classifier.}
Failure of the product test alone cannot exclude a theory outside
$\K$. For instance, take $B$ free on $\kappa$ discrete objects,
using a $\V$-small array without relations. Then
$G(E)=E^\kappa$ on $\K$ is $H_B|_\K$ and passes both tests
defining $\mathcal C_\kappa$. Yet no compact theory represents $G$.

Indeed take the two-element chain for $\Cat,\Lex$ and $\Spc_\U$
for $\Coc,\Log$. Each such $E$ has a simplicial model of cardinality
at most $\kappa$. For spaces use the small Kan complexes in $\U$,
of which there are at most $\kappa$, with small mapping complexes.
For compact $A$ the proof of Proposition~\ref{equiv} presents
$h_A(E)$ as a full subcategory of diagrams in $E$ on a small
category. Counting simplicial maps gives
\[
    |\pi_0(h_A(E)\core)|\leq\kappa^{<\kappa}=\kappa,
      \qquad |\pi_0(G(E)\core)|\geq 2^\kappa ,
\]
since $\kappa$ is strongly inaccessible and $E$ has two
inequivalent objects. Hence $\widehat G$ cannot be representable
by Lemma~\ref{rank}, although $H_B$ extends $G$.

\paragraph{An obstruction at one target.}
For tuples with a common bound, even this possibility disappears.
The obstruction is visible on cocones over a particular chain.

\begin{proposition}\label{bound}
In each row there is a compact target $E$ such that $F(E)$
in \eqref{example} is not a retract in $\Cat$ of $\D(B,E)$
for any $B\in\D$. In particular $F$ is not a retract of any
$H_B|_\K$.
\end{proposition}
\begin{proof}
Take $E$ to be a small skeleton of finite sets in the $\Cat$ and
$\Lex$ rows, and $\Spc_\U$ in the $\Coc$ and $\Log$ rows. These
are compact targets. For any $B$ the category $\D(B,E)$ admits
colimits of chains
\[
      M_0\longrightarrow M_1\longrightarrow\cdots
      \longrightarrow M_\alpha\longrightarrow\cdots
      \qquad(\alpha<\kappa)
\]
in which each transition $p_\alpha:M_0\to M_\alpha$ from the
first term has a right inverse.
Indeed, choose such inverses $s_\alpha$ and evaluate at $b\in B$.
The endomorphisms $s_\alpha(b)p_\alpha(b)$ of $M_0(b)$ take
fewer than $\kappa$ values up to homotopy. One value therefore
recurs cofinally. Between two indices $\alpha\leq\beta$ with that
value, the transition is an equivalence with inverse
$p_\alpha(b)s_\beta(b)$ in the homotopy category. For
the transition $t$ at $b$ we have $t p_\alpha=p_\beta$ and
$s_\beta p_\beta=s_\alpha p_\alpha$ there, whence
$t p_\alpha s_\beta=\id$ and $p_\alpha s_\beta t=\id$ by
cancelling the split epimorphism $p_\alpha$ in the second equality.
Every tail meets this subset in a nonempty filtered poset,
so the inclusion is cofinal. The subset has contractible
classifying space. The diagram there has only equivalences,
so its colimit is equivalent to any of its terms. Thus the
pointwise colimit in
$\Spc_\V$ belongs to $E$ at every $b$, although the cofinal set
may depend on $b$. This subset serves only to bound the size
of the value. We check preservation on the original chain.
Finite limits commute with this filtered colimit,
and small colimits commute with it as well. Since the inclusions
into $\Spc_\V$ preserve the operations required in each row, the
result lies in $\D(B,E)$ and is the desired colimit by fullness.

In any retract of $\D(B,E)$, every such chain has a
\emph{weakly initial cocone}, one admitting a map to every other
cocone. Indeed let $s$ and $r$ be a section and a retraction,
with $rs\simeq\id$. Apply $s$ to the chain, take a colimit and
apply $r$ to its cocone, identifying the source by this equivalence.
For any other cocone, apply $s$, use the colimit property, and
apply $r$ to the resulting map of cocones. Naturality of
$rs\simeq\id$ gives the required map. Neither functor has to
preserve colimits.

Now choose $T\subset\kappa$ with both $T$ and its complement
unbounded. Let $X_\alpha$ be the tuple with a singleton at
$i\in T\cap\alpha$ and the two-point set elsewhere, including at
$*$. Transitions collapse the coordinates that become singletons.
For coherence, first use the ordinary categories of finite
sets indexed by $S_\alpha$. The collapse maps define a section of
the Grothendieck construction over $\kappa$, since successive
collapses compose strictly. Its nerve maps to $F(E)$ by the
inclusions into $E^{S_\alpha}$ and the colimit cocone. This gives
the required chain. Each $X_0\to X_\alpha$ has a section, by choosing the same point in
each collapsed coordinate.

For $i<\kappa$ let $Y_i(z)$ have value $z\in E$ at $i$ and the
terminal object elsewhere. For any tuple $X$ we have naturally
\[
 \Map_{F(E)}(X,Y_i(z))\simeq\Map_E(X_i,z).
\]
Indeed at all sufficiently large stages only the factor at $i$
contributes to the mapping space. With fixed endpoints these
mapping spaces compute the one in the colimit, since filtered
colimits of spaces commute with the endpoint pullback in the
complete Segal nerve. Thus evaluation at $i$ has right adjoint
$Y_i$. For each ordinal $j\in\kappa\setminus T$ the constant two-point
diagram at coordinate $j$ gives a cocone to $Y_j(2)$ whose leg
from $X_0$ is the identity at $j$.

Fix a cocone $c$ with vertex $Z$ and a stage representing $Z$.
Its leg $c_0:X_0\to Z$
comes from a stage $\beta$, by the same filtered mapping space
calculation with both endpoints fixed. Beyond $\beta$ its
coordinate maps all agree with the base map, up to the endpoint
identifications. Choose $t\in T$ and $j\notin T$ beyond $\beta$.
At $t$ the map factors up to homotopy through the singleton
in $X_{t+1}$. Thus at $j$ it too is constant on components.
No postcomposition can give the identity on two components at $j$.
Hence $c$ admits no map to the cocone just constructed. There
is no weakly initial cocone in $F(E)$, proving the assertion.
\end{proof}

\subsection{What is lost at a single target}

Consider now the single target $\Spc_\U$. In the finite-limit case this takes us
outside $\K$, since $\Spc_\U$ is not essentially small. For a
small finitely complete $A$, its category of models there is
\[
             \Fun^\lex(A,\Spc_\U)\simeq
                            \Ind_\omega^\U(A^\op).
\]
This is the Ind criterion at rank $\omega$
\cite[Corollary~5.3.5.4]{HTT}. Its $\omega$-compact objects recover the idempotent completion
$\Idem(A^\op)$ \cite[Lemma~5.4.2.4]{HTT}.

This completion can enlarge the theory. For a field $k\in\U$, take $A$ to be a small model of the full
subcategory of perfect $k\times k$-complexes generated by the free
rank-one module under shifts in both directions and finite
colimits. This subcategory is stable, hence finitely complete.
The two Euler characteristics agree on the generator and remain
equal under shifts and cofibers. Consequently the retract $(k,0)$
is missing. Its idempotent cannot split in $A$, since any splitting
would exhibit the same retract in the ambient category. The
idempotent completion is all of $\operatorname{Perf}(k\times k)$.
Both summands of the free module are retracts, and their shifts
generate the perfect complexes by finite sums. The inclusion is
left exact and restriction gives an equivalence on space-valued
models, since idempotent completion leaves the Ind-category
unchanged.

In the geometric case $\Spc_\U$ itself is compact. Even here the
single target can fail to detect a proper quotient. Let $B$ be the complete atomless Boolean algebra
of regular opens of the real line, viewed as a frame. Every nonempty
regular open contains two disjoint open intervals. Its space-valued
sheaf topos is a Grothendieck logos and is nondegenerate, since its
subterminal objects recover $B$. A geometric functor from it to spaces induces a frame map
$B\to\{0,1\}$, since it preserves finite meets and arbitrary
small joins. Indeed a join is the image of a coproduct, and the
image is the colimit of the \v{C}ech nerve.
Such a map would make the complement of the join of all elements
sent to zero a nonzero atom. Indeed every nonzero element below this
complement must be sent to one, and two disjoint such elements cannot
exist. There is no such atom. The terminal logos also has no geometric
functor to spaces, since its initial and terminal objects coincide.
The unique geometric collapse from the sheaf logos to the terminal
logos therefore induces an equivalence of empty model categories at
spaces. Both classifiers are compact. Their semantics on all
Grothendieck targets distinguishes them by Corollary~\ref{restrict}.

\section{Directed comparisons}\label{gray}

Equation~\eqref{value} used an invertible comparison. If the
comparison has only a direction, two questions arise. When does a
transformation defined on presentations descend to theories? Once
it descends, which of its values are determined by the generic
model?

Use the Gray tensor and its two internal homs $\Fun_\ell$,
$\ell=\lx,\olx$, with the conventions of
\cite[Section~2.2]{AGH}. Write $\Nat_\ell(F,G)$ for their hom
categories. For $u:j\to k$ the comparison of a lax transformation
$\theta:F\to G$ has direction
\[
              \theta_u:G(u)\theta_j\longrightarrow\theta_k F(u).
\]
For an oplax transformation the direction is reversed. In either
case the strong transformations form a full subcategory of each
hom \cite[Corollary~2.7.12]{AGH}.

\subsection{Descent through a localization}

\begin{proposition}\label{descendlax}
Let $j:X\to Y$ be either enriched syntactic localization in
Theorem~\ref{syntax}. For any 2-category $Z$ and either variance,
restriction identifies $\Fun_\ell(Y,Z)$ with the sub-2-category
of $\Fun_\ell(X,Z)$ having
\begin{enumerate}
\item functors taking $W$ to equivalences,
\item transformations whose comparison on every $w\in W$ is
invertible,
\item all modifications between these transformations.
\end{enumerate}
\end{proposition}
\begin{proof}
Test by an arbitrary 2-category $K$. By the Gray adjunction a
$K$-diagram on the right before imposing conditions is a functor
$X\to\Fun_{\ell'}(K,Z)$, where $\ell'$ is the opposite variance.
It descends exactly when each $w$ gives an equivalence there, by
the enriched localization property. An equivalence in this
functor category is a transformation with equivalences as components
and invertible comparison cells. Indeed the adjunction criterion
of \cite[Corollary~4.2.10]{AGH} makes one side of an adjunction
strong in each variance. An equivalence has both adjoints.
Conversely a strong transformation with equivalence
components is an equivalence in the Cartesian functor category.
Evaluating this test on the objects and edges of $K$ gives
precisely the first two conditions, with no further restrictions
on its 2-cells.
This identifies the indicated locally full
subcategory by the marked Gray description
\cite[Proposition~2.7.11]{AGH}. Here we mark all equivalences
and the components containing arrows of $W$. Invertibility of a
comparison is invariant under equivalence of arrows.
\end{proof}

\subsection{The theory of directed operations}

Let $\J$ be a $\V$-small 2-category,
$G:\J\to\D$ a diagram of structures, and $F:\J\to\Cat$.
Our example is the inclusion $G:\K\hookrightarrow\D$.
The arrows of $\D$ still preserve structure. Only the naturality
comparisons over $\J$ change.

\begin{lemma}\label{graypow}
For $X:\J\to\Cat$ and a $\V$-small category $B$ there is a natural
equivalence
\begin{equation}\label{param}
 \Fun(B,\Nat_\ell(F,X))\simeq\Nat_\ell(F,X^B),
                 \qquad X^B(j)=\Fun(B,X(j)).
\end{equation}
Evaluation at the objects of $\J$ detects equivalences of
modifications.
\end{lemma}
\begin{proof}
Use the straightening theorem for directed transformations
\cite[Definition~3.5.9 and Corollary~3.5.10]{AGH} with the minimal
marking. For lax transformations use the 1-fibred $(0,1)$-fibrations
over $\J$, and for oplax transformations the 1-fibred
$(1,0)$-fibrations over $\J^\op$. In either case they form a full
sub-2-category of the Cartesian slice. Write $T$ for the relevant
base, $p_F:\int F\to T$ and $p_X:\int X\to T$ for the projections,
and $[Y,Z]$ for the underlying category of the cartesian internal
hom of 2-categories. The slice description gives the pullback
\[
 \Nat_\ell(F,X)\simeq
   [\textstyle\int F,\int X]\times_{[\int F,T]}\{p_F\},
\]
where the first map is postcomposition with $p_X$.
In this description a transformation is a functor over the base
and a modification is a strong transformation over the base.
A map over the base may fail to preserve the chosen lifts
of base 1-arrows. Equivalences of modifications are detected at the
objects of the source total category, proving the last assertion.

The total category for $B\times F$ is $B\times\int F$ over the base,
since constant diagrams unstraighten to products and products of
diagrams correspond to fiber products over the base. Applying
$\Fun(B,-)$ preserves the pullback. Currying in both terms now gives
\[
     \Fun(B,\Nat_\ell(F,X))\simeq\Nat_\ell(B\times F,X).
\]
More explicitly, a $B$-family of maps over the base with strong
interchange is a map out of this product over the base. The same
holds on replacing $B$ by $C\times B$ for any test category $C$,
so this is an equivalence of categories.

Finally transpose by $B\times-\dashv(-)^B$ in $\Cat$. The
transposes of $\alpha:B\times F\to X$ and $\beta:F\to X^B$ are
\[
      F\xrightarrow{\eta}(B\times F)^B
                     \xrightarrow{\alpha^B}X^B,\qquad
      B\times F\xrightarrow{B\times\beta}B\times X^B
                     \xrightarrow{\epsilon} X .
\]
Postcomposition by the two 2-functors preserves the direction
of comparisons. To see naturality of the strong unit and counit
on directed families, represent a lax family with parameter $K$
by $K\otimes\J\to\Cat$. Apply the unit or counit to this diagram
and precompose with the canonical map
\[
         ([1]\times K)\otimes\J\longrightarrow
                         [1]\times(K\otimes\J).
\]
Its components come from projection to $[1]$ and from projection
to $K$ tensored with $\J$. Only this direction is used
\cite[Warning~2.2.5 and Proposition~2.8.1]{AGH}. With any
parameter $C$ in place of $[1]$, write this map as $d_{C,K}$.
The two maps $d_{C\times C',K}$ and
$(1_C\times d_{C',K})d_{C,C'\times K}$ agree after each of the
three projections. The universal property of products gives the
coherent identifications for any number of parameters. For oplax
families put $\J$ on the left instead. Thus the construction
respects the two triangle identities on
families. At $(j,x)$ transposition is ordinary currying, so it
commutes with every evaluation. This gives inverse functors on
the entire hom categories and proves \eqref{param}.
\end{proof}

\begin{theorem}[Directed operations]\label{directed}
The category $S_\ell(F,G)=\Nat_\ell(F,UG)$ carries the structure
of an object of $\D$ pointwise. For any $B\in\D$ there is a
natural equivalence of categories
\begin{equation}\label{lax}
       \D(B,S_\ell(F,G))\ \simeq\
             \Nat_\ell(F,\D(B,G-)).
\end{equation}
\end{theorem}
\begin{proof}
Write $X=UG$. For each required shape $L$ the diagonal
$X\to X^L$ is strong. If an $L$-colimit is required, the pointwise
left adjoints of this diagonal give a left adjoint in the strong
diagram category. Indeed the mate at a transition is the comparison
for preservation of this colimit, hence invertible. This is
\cite[Corollary~4.2.12(1)]{AGH}. Part~(2) gives a right
adjoint for required limits. Their adjunctions persist under
inclusion into the directed functor category. Postcomposition on
the hom out of $F$ preserves adjunctions. By \eqref{param} the
induced diagonal is the diagonal of $S_\ell(F,G)$. Thus the
limits and colimits exist and are computed by evaluation at
$j\in\J$ and $x\in F(j)$. Such evaluations jointly detect equivalences
by Lemma~\ref{graypow}, so they detect universal cones by comparison
with the pointwise cones just constructed.
For $\Log$, apply the prism criterion of Lemma~\ref{powers} at
each evaluation to obtain descent. The size bound on $\J$ ensures
that the resulting category belongs to $\V$.

A functor $UB\to S_\ell(F,G)$ preserves the required structure
if and only if its composites with all evaluations do. Under
\eqref{param} this is precisely the requirement that the components
of the transformation land in
$\D(B,Gj)\subseteq\Fun(UB,UGj)$. These subcategories are full,
replete and preserved by the transitions. Thus a transformation
whose components land in them factors with all its comparison
cells and modifications. In the straightened description this is
restriction to the full subcategory in each fiber. A map over the
base factors if its object values lie in these fibers, since the
mapping categories between retained objects are unchanged by
restriction, as one sees by transport along the given base arrow.
This proves \eqref{lax}.
\end{proof}

Take $\J=\K$ and $G$ the inclusion. For $A,B\in\K$ this gives
\begin{equation}\label{weakhom}
            \Nat_\ell(h_A,h_B)
                    \simeq\D(B,S_\ell(h_A,G)).
\end{equation}
For strong transformations the left-hand side reduces to
$\K(B,A)$. The test for strength extends from a single
generic model to a generic family.

\begin{proposition}[Test at the generic family]\label{generic}
Let $F=\colim_{i\in I}h_{A_i}$ be as in Theorem~\ref{prothm}
and let $H:\K\to\Cat$. A lax or oplax transformation
$\theta:F\to H$ is strong if and only if $\theta_f(\xi_i)$
is invertible for every $i$ and every $f:A_i\to E$ in $\K$.
Evaluation at the family identifies the full subcategory satisfying
this condition with $\lim_{i\in I^\op}H(A_i)$. For $F=h_A$ the
test uses just $\id_A$ and recovers $H(A)$.
\end{proposition}
\begin{proof}
Assume the stated condition. For $g:E\to E'$ the lax composition
law gives
\[
 \theta_{gf}(\xi_i)\simeq
       \theta_g(F(f)\xi_i)\circ H(g)(\theta_f(\xi_i)).
\]
The oplax law reverses the arrows and the order of composition.
By two out of three, $\theta_g$ is invertible at $F(f)\xi_i$.
Every object of $F(E)$ is equivalent to one of these objects,
since the colimit is filtered and the cocone is strong. Thus
$\theta_g$ is invertible. The converse follows by evaluation.
The assertion about the full subcategory now follows by mapping
the colimit into $H$ in the strong functor category and using
Yoneda at each stage.
\end{proof}

\begin{example}\label{terminal}
Reconsider $x\mapsto\top_E$ on $\PrL$. If $A$ is free on
one object in $\Coc$, then $h_A(E)\simeq UE$. The constant
functors $t_E$ at $\top_E$ admit lax comparisons
$g\,t_E\to t_{E'}g$ for every left adjoint $g:E\to E'$.
Indeed the strong map $h_A\to *$ has componentwise right
adjoints selecting terminal objects. They assemble into a right
adjoint in the lax functor 2-category
\cite[Corollary~4.2.10(2)]{AGH}. The composite
$h_A\to *\to h_A$ is $t$ with the stated comparisons.

For $g:\Spc_\U\to\Spc_\U$ given by product with a discrete
two-point space the comparison collapses two points to one.
Thus $t$ lies outside the essential image of the strong endomorphisms.
\end{example}

For a base as large as $\D$, the result of \eqref{lax} takes
values in the corresponding larger category of structures with
the prescribed shapes fixed. Lemma~\ref{arity} only reduces
strong transformations to arities.

\section{Changing the structure}\label{square}

For strong operations, freely adding structure to the theory
amounts to restricting the model functor along a forgetful functor.
We use this observation to compare free constructions, then examine
the effect of changing the presentation or the enriching category.

Let $V:\D'\to\D$ be any edge of the forgetful square
\[
\begin{tikzcd}[column sep=large]
 \Log\arrow[r,"V_c"]\arrow[d,"V_l"']&
              \Coc\arrow[d,"U_c"]\\
 \Lex\arrow[r,"U_l"']&\Cat .
\end{tikzcd}
\]
Let $L_V$ be the left adjoint of $V$
\cite[Theorem~1.2 and Section~7]{I}. For $A\in\D$ and
$E\in\D'$ there are natural equivalences
\begin{equation}\label{change}
      H^{\D'}_{L_V A}(E)\simeq H^\D_A(VE),\qquad
      \Str_{\D'}(H^\D_A V)\simeq L_V A .
\end{equation}
The first equivalence sends $f:L_V A\to E$ to $V(f)$ composed with
the unit at $A$. In degree $n$ of the complete Segal nerve it
is the ordinary adjunction at $E^{[n]}$, since $V$ preserves
powers. Composition gives strong naturality in $E$, hence an
enriched left adjoint by representability. Reconstruction gives
the second equivalence. The left adjoints preserve compact
theories since the forgetful functors preserve $\kappa$-filtered
colimits. The compact logos $\Spc_\U$ remains compact in
$\Coc$. Its image in $\Lex$ is no longer compact, since it has
more than a small set of equivalence classes of objects.

\paragraph{The free logos.}
For an unstructured $A$, both paths of left adjoints represent
$E\mapsto\Fun(A,UE)$. Write $L$ for free finite limits and $P$
for relative small cocompletion. The free logos has underlying
category $PLA$ \cite[Proposition~7.1]{I}. For compact $A$ this
is the presheaf category on $LA$. The comparison of associative
monads in \cite[Theorem~1.1]{III} identifies the crossing
$\lambda:LP\to PL$. The multiplication at $A$ is the underlying
map of the geometric extension of $\id_{PLA}$ along the free unit
at $PLA$. With $m$ and $\ell$ the multiplications of $P$ and
$L$, respectively, the formula is
\[
 PLPL\xrightarrow{P\lambda L}PPLL
       \xrightarrow{mLL}PLL\xrightarrow{P\ell}PL .
\]
The comparison of monads supplies compatibility with iteration.
Here $PL$ freely adds structure to a category. In
Section~\ref{present}, $T$ freely adds terms to an array, before
passage to the category it presents.

\paragraph{Split models.}
In the geometric row, passage to contexts identifies the
localization of simplex-parameterized split models and strict
maps with the underlying category of $\Log$
\cite[Theorem~1.1]{IV}. Theorem~\ref{syntax} therefore identifies
that localization with the ordinary localization of raw arrays.
To recover noninvertible transformations, transport the diagram
of powers across this equivalence as in
\cite[Section~11.2]{IV}. For classifiers $A,E$, degree $n$ of
the desired hom nerve is
\[
                   \Map_{\Log}(A,E^{[n]}).
\]
The diagram includes the face and degeneracy operators.
The mapping space at $n=0$ alone would omit this information.

\paragraph{Other enriching categories.}
Under the hypotheses of \cite[equation~(1.2)]{IIIb}, the argument
of \eqref{arrowtest} works for other bases. Let $\M$ be presentably
symmetric monoidal and generated under filtered colimits by its
compact objects. Assume that the unit $\one$ is compact and that
compact objects are closed under tensor products. Here compact
means $\omega$-compact.
Let $\B$ be an $\M$-category with cotensors by compact $d$, and
let $F:\B\to\M$ be enriched. Suppose that $b$ represents
$\Map_\M(\one,F-)$ on the underlying category. The corresponding
enriched map $\epsilon:\B(b,-)\to F$ is an equivalence precisely
when, for every $x$ and every such $d$, the comparison
\[
                 \Map_\M(\one,F(x^d))
                     \longrightarrow\Map_\M(d,F(x))
\]
is an equivalence. Indeed $\B(b,x^d)\simeq[d,\B(b,x)]$, where
$[-,-]$ is internal hom. Under the representing equivalence at
$x^d$ the displayed map is $\Map_\M(d,\epsilon_x)$. Compact
generation proves the assertion. This is the cotensor argument
used for filtered presentations in \cite[Theorem~3.1]{IIIb}.
For categories the point and the walking arrow already detect
equivalences. An extension of the raw syntax to other bases
would also need the corresponding formation and comparison rules.

\paragraph{Returning to the generic model.}
We can now answer the opening question. A theory with a generic model gives the value
$\theta_A(\id_A)$ in \eqref{value}. On compact targets a functor
passing the two tests gives compatible values
$\theta_{A_i}(\xi_i)$, one at each member of its generic family.
They determine $\theta$ by Corollary~\ref{restrict}.
Proposition~\ref{lift} decides when a universal model in a
compact target induces the entire family. In \eqref{example}
each tuple has a bound. No bound works for the generic family.


\newpage
\begin{thebibliography}{AGH25}
\small\raggedright
\setlength{\baselineskip}{12.4pt}
\setlength{\itemsep}{2pt plus 1pt}
\setlength{\parsep}{0pt}

\bibitem[AGH25]{AGH}
F.~Abell\'an, A.~Gagna, and R.~Haugseng,
\emph{Straightening for lax transformations and adjunctions of
$(\infty,2)$-categories},
Selecta Math. (N.S.) \textbf{31} (2025), article~85.
\href{https://arxiv.org/abs/2404.03971v2}{arXiv:2404.03971v2}.

\bibitem[Ane19]{Anel}
M.~Anel, \emph{Logos theory}, in
\href{https://ncatlab.org/nlab/show/HoTT2019+Summer+School+open+problems+list\#mathieu_anel_logos_theory}{HoTT 2019 Summer School open problems list},
Carnegie Mellon University, August 2019.

\bibitem[BG19]{BG}
J.~Bourke and R.~Garner, \emph{Monads and theories},
Adv. Math. \textbf{351} (2019), 1024--1071.
\href{https://arxiv.org/abs/1805.04346v2}{arXiv:1805.04346v2}.

\bibitem[DL07]{DL}
B.~J.~Day and S.~Lack, \emph{Limits of small functors},
J. Pure Appl. Algebra \textbf{210} (2007), 651--683.
\href{https://arxiv.org/abs/math/0610439}{arXiv:math/0610439}.

\bibitem[GH15]{GH}
D.~Gepner and R.~Haugseng, \emph{Enriched $\infty$-categories via
non-symmetric $\infty$-operads}, Adv. Math. \textbf{279} (2015), 575--716.
\href{https://arxiv.org/abs/1312.3178v4}{arXiv:1312.3178v4}.

\bibitem[Hei24]{Hei}
H.~Heine, \emph{The higher algebra of weighted colimits}, preprint, 2024.
\href{https://arxiv.org/abs/2406.08925v2}{arXiv:2406.08925v2}.

\bibitem[Hei25]{Bi}
H.~Heine, \emph{On bi-enriched $\infty$-categories}, preprint, 2025.
\href{https://arxiv.org/abs/2406.09832v3}{arXiv:2406.09832v3}.

\bibitem[Hin23]{Hin}
V.~Hinich, \emph{Colimits in enriched $\infty$-categories and Day
convolution}, Theory Appl. Categ. \textbf{39} (2023), no.~12, 365--422.
\href{https://arxiv.org/abs/2101.09538v2}{arXiv:2101.09538v2}.

\bibitem[JT07]{JT}
A.~Joyal and M.~Tierney, \emph{Quasi-categories vs Segal spaces},
in \emph{Categories in Algebra, Geometry and Mathematical Physics},
Contemp. Math. \textbf{431} (2007), 277--326.
\href{https://arxiv.org/abs/math/0607820}{arXiv:math/0607820}.

\bibitem[Kel82]{Kelly}
G.~M.~Kelly,
\href{https://www.numdam.org/item/CTGDC_1982__23_1_3_0/}{\emph{Structures
defined by finite limits in the enriched context, I}},
Cahiers Topologie G\'eom. Diff\'erentielle \textbf{23} (1982), 3--42.

\bibitem[Law04]{Law}
F.~W.~Lawvere, \emph{Functorial semantics of algebraic theories},
Repr. Theory Appl. Categ. \textbf{5} (2004), 1--121.
\href{https://www.tac.mta.ca/tac/reprints/articles/5/tr5.pdf}{Reprint}.

\bibitem[LP24]{LP}
R.~B.~B.~Lucyshyn-Wright and J.~Parker,
\emph{Enriched structure-semantics adjunctions and monad-theory
equivalences for subcategories of arities},
Theory Appl. Categ. \textbf{41} (2024), 1873--1918.
\href{https://arxiv.org/abs/2305.07076v2}{arXiv:2305.07076v2}.

\bibitem[Lur09]{HTT}
J.~Lurie, \emph{Higher Topos Theory}, Annals of Mathematics Studies
\textbf{170}, Princeton University Press, 2009.
\href{https://people.math.harvard.edu/~lurie/papers/highertopoi.pdf}{Online edition}.

\bibitem[Mar26]{Mar}
Y.~Maruyama, \emph{Higher duality theory. Geometric HoTT and classifying
$\oo$-toposes}, preprint, 2026.
\href{https://arxiv.org/abs/2611.29830v1}{arXiv:2611.29830v1}.

\bibitem[Rez01]{Rezk}
C.~Rezk, \emph{A model for the homotopy theory of homotopy theory},
Trans. Amer. Math. Soc. \textbf{353} (2001), 973--1007.
\href{https://arxiv.org/abs/math/9811037v3}{arXiv:math/9811037v3}.

\bibitem[Sun26a]{I}
Z.~Sun, \emph{Higher Theories and the Algebra of Logoi},
Zenodo preprint, v1, 2026.
\href{https://doi.org/10.5281/zenodo.25554215}{doi:10.5281/zenodo.25554215}.

\bibitem[Sun26b]{II}
Z.~Sun, \emph{A Syntax for Higher Geometric Theories},
Zenodo preprint, v1, 2026.
\href{https://doi.org/10.5281/zenodo.25577661}{doi:10.5281/zenodo.25577661}.

\bibitem[Sun26c]{III}
Z.~Sun, \emph{Distributive Laws and the Monad of Logoi},
Zenodo preprint, v1, 2026.
\href{https://doi.org/10.5281/zenodo.25635229}{doi:10.5281/zenodo.25635229}.

\bibitem[Sun26d]{IIIb}
Z.~Sun, \emph{Compact Weights and Enriched Distributive Laws},
Zenodo preprint, v1, 2026.
\href{https://doi.org/10.5281/zenodo.25653014}{doi:10.5281/zenodo.25653014}.

\bibitem[Sun26e]{IV}
Z.~Sun, \emph{Strictification and Morita Equivalence for Geometric HoTT},
Zenodo preprint, v1, 2026.
\href{https://doi.org/10.5281/zenodo.25691059}{doi:10.5281/zenodo.25691059}.

\end{thebibliography}
\end{document}